\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{linkblue}{RGB}{20,60,120}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
  pdfdisplaydoctitle=true,
  pdftitle={Rationality of Long Arithmetic Progressions in Multiplicative Groups},
  pdfauthor={Sunghyeon Jo},
  pdfkeywords={arithmetic progressions, multiplicative rank, algebraic numbers}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\title{Rationality of Long Arithmetic Progressions\\in Multiplicative Groups}
\author{Sunghyeon Jo\\[.2em]{\normalsize QED, Georgia Tech}}
\date{December 21, 2026}

\begin{document}
\maketitle
\begin{abstract}
Let $G$ be a subgroup of $\C^\times$ generated by $n$ elements.
We prove that, for all sufficiently large $n$, every arithmetic
progression of more than $2n$ distinct terms in $G$ can be scaled
to a progression of integers. The threshold for $n$ is independent
of the generators. We weight the terms of the progression using
the orthogonal projection onto the kernel of a matrix of valuations
and logarithms.
\end{abstract}

\section{Introduction}
The multiplicative group generated by the first $n$ primes contains
the progression $1,2,\ldots,p_{n+1}-1$, where $p_{n+1}$ is the next
prime. Its length is asymptotic to $n\log n$. How long can a
progression in a group with $n$ generators be if no common scaling
makes all its terms integers?

A progression $a,a+b,\ldots,a+(L-1)b$ with $b\ne0$ and $L\ge2$
is \emph{rational up to scale} if some nonzero complex multiple of
it consists entirely of integers. This is equivalent to $a/b\in\Q$.
Indeed, a multiplier that makes the terms integral also makes their
differences integral. Conversely, if $a/b=u/v$ with $u,v\in\Z$
and $v\ne0$, the multiplier $v/b$ gives the progression
$u,u+v,\ldots,u+(L-1)v$.

\begin{theorem}\label{thm:main}
There is an absolute $n_0$ such that the following holds for every
$n\ge n_0$. Let $G\le\C^\times$ be generated by $n$ elements.
For every integer $L>2n$ and all $a,b\in\C$ with $b\ne0$,
\[
 a,a+b,\ldots,a+(L-1)b\in G
 \quad\Longrightarrow\quad a/b\in\Q .
\]
\end{theorem}

The conclusion fails for $n=1$. If $\varphi=(1+\sqrt5)/2$ is the
golden ratio, the group generated by $\varphi$ contains the progression
\[
 1,\qquad \varphi^2=1+\varphi,\qquad \varphi^3=1+2\varphi .
\]
Its common difference is $\varphi$ and $1/\varphi\notin\Q$.
For every $n$, the progression $1,1+\mathrm i,\ldots,1+n\mathrm i$
lies in the group generated by its last $n$ terms and is not rational
up to scale. The optimal asymptotic constant is open.

Hajdu \cite{H} and Hajdu and Luca \cite{HL} studied the length of
progressions in linear combinations of group elements. In $G$ itself,
a progression of length $L$ contains $\gg L/\log L$ multiplicatively
independent terms \cite[Theorem~2.1]{Jo}. At most $n$ terms can be
independent, so $L\ll n\log n$. The first example shows that this
order is sharp.

Write $[L]=\{1,\ldots,L\}$ and express the progression as $b([L]-\xi)$,
where $\xi=1-a/b$ is the \emph{shift}. For each fixed algebraic
irrational $\xi$, a result of Mine \cite{Mine} implies $L\le2n$
for all sufficiently large $n$ depending on $\xi$.
Theorem~\ref{thm:main} is uniform even when the degree and height
of $\xi$ grow with $L$.

\subsection{Reduction to a rank bound}\label{sec:reduction}
A \emph{balanced relation} on $[L]-\xi$ is a vector
$m=(m_1,\ldots,m_L)\in\Z^L$ satisfying
\begin{equation}\label{eq:bal}
 \sum_{j=1}^L m_j=0,\qquad
 \prod_{j=1}^L(j-\xi)^{m_j}=1.
\end{equation}
The first condition makes the second invariant under a common scaling.
Suppose that $b([L]-\xi)\subseteq G=\langle g_1,\ldots,g_n\rangle$.
Choose exponent vectors $z_j\in\Z^n$ with
$b(j-\xi)=\prod_{i=1}^n g_i^{z_{ji}}$.
Every integer dependence among the augmented exponent vectors
$(1,z_j)$ gives a balanced relation. By clearing denominators in a
rational basis of the space of dependences we obtain at least
$L-n-1$ relations linearly independent over $\R$.

If $\xi$ is transcendental, clearing negative exponents in
\eqref{eq:bal} gives a polynomial identity between products of
the distinct factors $j-X$. Unique factorization forces $m=0$,
so $L\le n+1$.

Now fix an algebraic irrational $\xi$. Building on work of Cassels
and Worley \cite{Cassels,W}, Mine \cite[Corollary~1.3]{Mine} shows
that for all sufficiently large $L$ there are more than $0.543L$
indices $j$ for which a prime ideal divides $j-\xi$ and no other
term, after clearing a common ideal denominator. Taking valuations
in \eqref{eq:bal} forces $m_j=0$ at every such index, since the common
denominator cancels. The span of the relations thus has dimension
less than $L-0.543L$, giving $n+1>0.543L$. Here the threshold for
$L$ depends on $\xi$. We use the following uniform bound instead.

\begin{proposition}[Uniform rank bound]\label{prop:rank}
There is an absolute $L_0$ such that for every $L\ge L_0$ and
every algebraic $\xi\in\C\setminus\Q$ there is a real matrix $W$
with $L$ columns satisfying
\[
 Wm=0\ \text{for every balanced relation }m,\qquad
 \rank W>\frac{L+1}{2}.
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:rank}]
Suppose $\xi\notin\Q$ and $L\ge 2n+1\ge L_0$. Since $L>n+1$,
the transcendental case is impossible. For algebraic $\xi$, the
$L-n-1$ independent relations give $\rank W\le n+1$, whereas
Proposition~\ref{prop:rank} gives $\rank W>(L+1)/2\ge n+1$.
\end{proof}

\subsection{Proof outline}
To obtain a linear bound for irrational shifts, we use the matrix
$W$ of valuations and logarithms from \cite[\S\S4--5, 8]{Jo}.
Section~\ref{sec:matrix} constructs $W$ and bounds the contribution
of each residue class.

We weight each index by the squared length of the projection of
its coordinate vector onto $\ker W$. The weights sum to $\dim\ker W$.
A prime ideal singling out one index forces its weight to vanish.
For primes up to $\sqrt L$, we use a second moment
estimate to control the contribution from indices with large weights.

The prime ideal estimate in Lemma~\ref{lem:primes} uses the extended
Riemann hypothesis for Dedekind zeta functions proved in \cite{ERH}.
The resulting bound enters both the fixed-degree argument in
Section~\ref{sec:weights} and the large-prime estimate for growing
degree up to $L^{1/3}$ in Section~\ref{sec:large}.
For larger degrees we use the fact that two residue classes at
distinct primes above $\sqrt L$ meet at most once in $[L]$.

\section{The valuation matrix}\label{sec:matrix}
We now prove Proposition~\ref{prop:rank}. Fix an algebraic irrational
$\xi$ of degree $d$ and write $\ell=\log L$. All logarithms are natural.
Estimates are for $L\to\infty$ and are uniform in $\xi$, with absolute
implied constants unless a dependence is indicated.

\subsection{Construction}
Let $P\in\Z[X]$ be the primitive irreducible polynomial of $\xi$,
with positive leading coefficient $c$ and discriminant $\Delta$.
Write $\rho_1,\ldots,\rho_d$ for its complex roots. At each rational
prime $p$ write $\rho_{p,1},\ldots,\rho_{p,d}$ for the roots in
$\overline{\Q}_p$. We normalize $v_p(p)=1$. Thus $v_p$ takes
integer values on $\Q^\times$ but may take fractional values on
$\overline{\Q}_p^\times$.

We use the height
\[
 H=\frac1d\left(\log c+\sum_{i=1}^d\log(L+|\rho_i|)\right)\ge\ell .
\]
The factor $H$ normalizes the columns to have sum one. It also
controls the discriminant. Since
$|\rho_i-\rho_{i'}|\le(L+|\rho_i|)(L+|\rho_{i'}|)$, the product
formula for $\Delta$ gives
\begin{equation}\label{eq:height}
 \log|c\Delta|\le (2d-1)dH.
\end{equation}

Let $x_+=\max(x,0)$ and set $t_{p,i}(x)=(v_p(x-\rho_{p,i}))_+$
for $x\in\Z$. Give each $j\in[L]$ a column of $W$. Its entries are
\begin{equation}\label{eq:rows}
 u_{\infty,i}(j)=\frac1{dH}\log\frac{L+|\rho_i|}{|j-\rho_i|},
 \qquad
 u_{p,i}(j)=\frac{\log p}{dH}\,t_{p,i}(j).
\end{equation}
We call the $u_{\infty,i}$ the infinite rows and the $u_{p,i}$
the rows at $p$. All entries are nonnegative.

\begin{lemma}\label{lem:matrix}
After discarding zero rows, $W$ is finite, each column sums to one,
and $Wm=0$ for every balanced relation $m$.
\end{lemma}
\begin{proof}
Fix $p$ and put $\eta_i=\min(0,v_p(\rho_{p,i}))$. The minimum
valuation of the coefficients of a polynomial is additive under
multiplication. Indeed, divide each factor by a coefficient of
minimum valuation and reduce modulo the maximal ideal. The product
of the two nonzero reductions is nonzero. Applying this to $P$,
which is primitive, gives $v_p(c)+\sum_i\eta_i=0$.

If $\eta_i<0$, then $v_p(j-\rho_{p,i})=\eta_i$ for every integer
$j$. These constant terms cancel $v_p(c)$, leaving
\begin{equation}\label{eq:gauss}
 v_p(P(j))=\sum_{i=1}^d t_{p,i}(j).
\end{equation}
Only primes dividing $\prod_jP(j)\ne0$ occur. Their rows sum to
$\log|P(j)|/(dH)$ in column $j$. Factoring $P(j)$ over $\C$ shows
that the infinite rows sum to $1-\log|P(j)|/(dH)$.

The equalities in \eqref{eq:bal} persist under each embedding of
$\Q(\xi)$. For an integral $p$-adic root, all valuations
$v_p(j-\rho_{p,i})$ are nonnegative, so taking positive parts
leaves the row unchanged. For a nonintegral root it makes the row
zero. Thus taking valuations gives $\langle u_{p,i},m\rangle=0$.
For the infinite rows take logarithms of absolute values and use
$\sum_j m_j=0$ to cancel the constant term.
\end{proof}

\subsection{Residue classes and row maxima}
At a prime $p$ truncate each valuation at one and put
\[
 \alpha_{p,i}(x)=\min\{1,t_{p,i}(x)\},\qquad
 C_p(x)=\sum_i\alpha_{p,i}(x),\qquad
 \lambda_p=\sum_{x\bmod p}C_p(x).
\]
By the ultrametric inequality, $\alpha_{p,i}$ is constant on each
residue class modulo $p$ and is positive on at most one class.
Several roots can contribute to that class. The discriminant bounds
their combined contribution.

\begin{lemma}[Weights in a residue class]\label{lem:local}
For every prime $p$,
\begin{equation}\label{eq:local}
 \lambda_p\le d,\qquad
 \sum_{x\bmod p}C_p(x)^2\le\lambda_p+v_p(\Delta).
\end{equation}
\end{lemma}
\begin{proof}
The first inequality follows by summing over roots. In the second,
the squares of the individual weights sum to at most $\lambda_p$.
For the cross terms, use $v_p(c)=-\sum_i\eta_i$ to write
\[
 v_p(\Delta)=2\sum_{i<i'}
 \bigl(v_p(\rho_{p,i}-\rho_{p,i'})-\eta_i-\eta_{i'}\bigr).
\]
Each summand is nonnegative by the ultrametric inequality. If both
roots contribute at $x$, then $\eta_i=\eta_{i'}=0$ and
\[
 v_p(\rho_{p,i}-\rho_{p,i'})
 \ge\min\{\alpha_{p,i}(x),\alpha_{p,i'}(x)\}
 \ge\alpha_{p,i}(x)\alpha_{p,i'}(x).
\]
The last inequality uses the truncation at one. Each pair contributes
in at most one class.
\end{proof}

In each row $u$ choose a maximizing index $h_u$ and write
\[
 u=\beta_u e_{h_u}+w_u,\qquad \beta_u=u(h_u).
\]
Here $e_j$ is the $j$th coordinate vector. We call $w_u$ the
\emph{tail} of the row, and denote the tails in \eqref{eq:rows}
by $w_{\infty,i}$ and $w_{p,i}$.

\begin{lemma}[Spacing of the indices]\label{lem:spacing}
For $1\le y\le z\le L$, put
\[
 A(y,z)=\frac1{dH}\sum_{y<p\le z}\frac{\lambda_p\log p}{p}.
\]
The tails vanish at primes $p>L$, and
\begin{equation}\label{eq:A}
 \frac1L\sum_{y<p\le z}\sum_i\|w_{p,i}\|_1\le A(y,z)+O(1/H),
 \qquad
 \|w_{\infty,i}\|_2\ll\frac{\sqrt L}{dH}.
\end{equation}
\end{lemma}
\begin{proof}
Take $u=u_{p,i}$ and write $h=h_u$, $t=t_{p,i}$. If $j\ne h$, then
\begin{equation}\label{eq:spacing}
 t(j)\le\min\{t(h),v_p(j-h)\}\le\alpha_{p,i}(h)v_p(j-h).
\end{equation}
Indeed, if $t(j)>0$, the valuation of the difference of
$j-\rho_{p,i}$ and $h-\rho_{p,i}$ is at least $t(j)$.
The second inequality holds because $v_p(j-h)$ is either zero or a
positive integer, even when $t(h)$ is fractional.

For each $r\ge1$ at most $\lfloor(L-1)/p^r\rfloor$ indices other
than $h$ are congruent to $h$ modulo $p^r$. Thus
\[
 \sum_{j\ne h}v_p(j-h)\le \sum_{r\ge1}\frac{L}{p^r}=\frac{L}{p-1}.
\]
This sum vanishes for $p>L$. Summing \eqref{eq:spacing} over roots
at $p$ bounds the total tail there by
$L\lambda_p\log p/(dH(p-1))$. Replacing $p-1$ by $p$ in the
normalized sum costs $O(1/H)$ since $\lambda_p\le d$ and
$\sum_p(\log p)/(p(p-1))<\infty$.

In an infinite row remove an index nearest to $\rho_i$. The $r$th
nearest remaining index is at distance at least $r/2$, since a disk
of radius $\delta$ contains at most $2\delta+1$ integers.
If $|\rho_i|>2L$, the ratio in \eqref{eq:rows} is at most $3$.
Otherwise the squared norm of the tail is at most
$(dH)^{-2}\sum_{r\le L}\log^2(6L/r)\ll L/(dH)^2$.
\end{proof}
\section{A second moment for small primes}\label{sec:second}
Write $s=\rank W$, $k=L-s$ and $\tau=k/L$. Our goal is
$\tau<(L-1)/(2L)$. The prime sum $A(y,z)$
from Lemma~\ref{lem:spacing} will control both moments of the
small-prime contribution.

\subsection{A uniform prime sum}
\begin{lemma}\label{lem:primes}
For $1\le y\le z\le L$ we have
\begin{equation}\label{eq:primes}
 A(y,z)\le
 \begin{cases}
 \log(z/y)/H+o(1) & \text{throughout the range},\\
 \log(z/y)/(dH)+o(1) & \text{if }y\ge d^2\ell^4 .
 \end{cases}
\end{equation}
For fixed $d$ the second estimate holds throughout the range.
\end{lemma}
\begin{proof}
The first estimate follows from $\lambda_p\le d$ and Mertens'
estimate. For fixed $d$ the primes up to $d^2\ell^4$ therefore
contribute only $O_d(\log\ell/\ell)$.

For the second estimate let $K=\Q(\xi)$, with absolute discriminant
$D_K$. We first verify $D_K\le|\Delta|$, allowing $P$ to be nonmonic.
Writing $P(X)=\sum_{r=0}^d c_rX^r$ with $c_d=c$, we have
\[
 \theta_j=\sum_{r=d-j+1}^d c_r\xi^{r-d+j}
        =-\sum_{r=0}^{d-j} c_r\xi^{r-d+j}
 \qquad(1\le j<d).
\]
In each $p$-adic embedding the first expression is integral if
$v_p(\xi)\ge0$, and the second is integral otherwise. Hence
$1,\theta_1,\ldots,\theta_{d-1}$ span a lattice in the ring of
integers. The change of basis from the power basis has determinant
$c^{d-1}$, so the lattice has discriminant $\Delta$. The index
formula gives the claim.

For $p\nmid c\Delta$, the roots are integral with distinct reductions.
Thus $\lambda_p$ counts the roots in $\F_p$. By Hensel's lemma each
lifts to $\Z_p$ and gives an embedding of $K$ into $\Q_p$. Reducing
the ring of integers modulo $p$ under this embedding gives a prime
ideal of norm $p$. Distinct roots give distinct ideals since the
integral element $c\xi$ has distinct residues.

Let $\psi_K(x)=\sum_{(\mathrm N\mathfrak p)^r\le x}\log\mathrm N\mathfrak p$,
where $\mathfrak p$ runs over prime ideals and $r\ge1$. By
\cite{ERH}, the extended Riemann hypothesis holds for the Dedekind
zeta function of $K$. Thus Greni\'e and Molteni
\cite[Corollary~1.2]{GM} give
\begin{equation}\label{eq:PI}
 |\psi_K(x)-x|\ll\sqrt x\bigl(\log(2D_K)\log x+d\log^2 x\bigr)
 \qquad(x\ge100).
\end{equation}
Suppose $d^2\ell^4\le y\le z\le L$. The primes dividing $c\Delta$
contribute at most $\log|c\Delta|/(yH)\ll d^2/y$ by
\eqref{eq:height}. Counting the other primes by the ideals above gives
\[
 A(y,z)\le\frac1{dH}\int_{(y,z]}\frac{d\psi_K(x)}x
         +O(d^2/y)
 \le\frac{\log(z/y)}{dH}
       +O\!\left(\frac{d\ell}{\sqrt y}+\frac{d^2}{y}\right).
\]
Indeed, \eqref{eq:height} and $H\ge\ell$ bound the error in
\eqref{eq:PI} by $O(\sqrt x\,d^2H\ell)$ on this interval.
Partial summation and division by $dH$ cancel the height factor,
leaving an error $o(1)$ even as $K$ varies.
\end{proof}

\begin{remark}[The unweighted bound]
The row maxima sum to at most $s$ by Riazanov and Vyalyi
\cite[Theorem~4.3]{RV}. Thus $\sum_u\|w_u\|_1\ge k$.
For fixed $d$, Lemmas~\ref{lem:spacing} and~\ref{lem:primes} give
\[
 \tau\le\frac1L\sum_u\|w_u\|_1
      \le A(1,L)+O(1/H)\le\frac1d+o(1).
\]
Here the infinite tails contribute $O(1/H)$ by Cauchy--Schwarz.
This suffices for fixed $d\ge3$. In degree two it gives only
$\tau\le1/2+o(1)$.
\end{remark}

\subsection{Weighting the columns}\label{sec:weights}
Let $Q$ be the orthogonal projection onto $\ker W$ and put
$q_j=Q_{jj}=\|Qe_j\|_2^2$. Thus $0\le q_j\le1$ and
$\sum_jq_j=\operatorname{tr}Q=k$. Every row $u$, viewed as a vector
in $\R^L$, satisfies $Qu=0$. In particular, a row supported on
$\{j\}$ forces $q_j=0$. Multiplying column $j$ by $q_j$ and using
the column sums gives the identity
\begin{equation}\label{eq:trace}
 \tau=M+\frac1L\sum_u\langle q,w_u\rangle,\qquad
 M=\frac1L\sum_u\beta_u q_{h_u}.
\end{equation}

Put $R=\sqrt L$. This cutoff ensures that the common period of two
distinct primes up to $R$ is at most $L$. For larger primes, two
residue classes at distinct primes meet at most once in $[L]$.

Choose $j$ uniformly from $[L]$. Define
\[
 F(j)=\frac1{dH}\sum_{p\le R}C_p(j)\log p,\qquad
 T_{>R}=\frac1L\sum_{R<p\le L}\sum_i\langle q,w_{p,i}\rangle .
\]
In $F$ we cap the small-prime valuations at one and retain even
the row maxima. Splitting each small-prime tail valuation $t$ as
$\min(t,1)+(t-1)_+$ therefore gives
\begin{equation}\label{eq:split}
 \tau-M\le
 \underbrace{\frac1L\sum_i\langle q,w_{\infty,i}\rangle}_{\text{infinite rows}}
 +\underbrace{\E[q_j F(j)]}_{\text{capped valuations}}
 +\underbrace{\frac1H\sum_{p\le R}\frac{\log p}{p(p-1)}}_{\text{excess}}
 +\underbrace{T_{>R}\rlap{.}}_{\text{large primes}}
\end{equation}
The first term is $O(1/H)$ by \eqref{eq:A}. For the third term,
\eqref{eq:spacing} bounds the excess in a row with maximum at $h$
by $(v_p(j-h)-1)_+$ for $j\ne h$. Counting divisibility by $p^r$
for $r\ge2$ gives at most $\sum_{r\ge2}L/p^r=L/(p(p-1))$ per row
before normalization. This term is also $O(1/H)$.

It remains to control how much of $F$ can be concentrated on columns
with large $q_j$. Since $\E q_j=\tau$ and $q_j^2\le q_j$, we have
$\Var(q_j)\le\tau(1-\tau)$. Cauchy--Schwarz applied to the covariance
of $q_j$ and $F(j)$ now gives
\begin{equation}\label{eq:main}
 \tau\le M+\tau\,\E F+\sqrt{\tau(1-\tau)\Var F}+T_{>R}+o(1).
\end{equation}

\begin{lemma}[Small-prime moments]\label{lem:moments}
Uniformly in $\xi$,
\[
 \E F=A(1,R)+o(1),\qquad
 \Var F\le\frac1{dH}\int_1^R A(t,R)\,\frac{dt}{t}+o(1).
\]
\end{lemma}
\begin{proof}
Each class modulo $m$ occurs in $[L]$ with frequency within $1/L$
of $1/m$. Replacing the average of $C_p$ by its mean $\lambda_p/p$
over a full period thus costs at most $d/L$. For $C_p C_{p'}$ the
cost is at most $d^2/L$. Indeed, the sum over one period is
$\lambda_p\lambda_{p'}$ for distinct primes by the Chinese remainder
theorem, and at most $\lambda_p^2$ for $p=p'$. The total errors in
the first and second moments are respectively
\[
 O\!\left(\frac{\sum_{p\le R}\log p}{LH}\right)
 \quad\text{and}\quad
 O\!\left(\frac{(\sum_{p\le R}\log p)^2}{LH^2}\right).
\]
Both are $o(1)$ since $\sum_{p\le R}\log p\ll R$ and $R^2=L$.

Over a full period distinct primes have zero covariance. For the
diagonal terms, bound each variance by the second moment and use
\eqref{eq:local} to get
\[
 \Var F\le\frac1{d^2H^2}
 \sum_{p\le R}\frac{\log^2 p}{p}
       \bigl(\lambda_p+v_p(\Delta)\bigr)+o(1).
\]
The discriminant contributes $O(\log|\Delta|/(dH)^2)=O(1/H)$
by \eqref{eq:height}, since $(\log p)/p\le1$. In the remaining sum
write one factor $\log p$ as $\int_1^p dt/t$ and interchange the sum
and the integral.
\end{proof}

\paragraph{Fixed degree.}
Along any sequence with $L\to\infty$ we may pass to a subsequence
on which $d$ is constant or tends to infinity. Suppose first that
$d$ is constant. The second bound in \eqref{eq:primes} applies over
the whole integral in Lemma~\ref{lem:moments}. Since
$\int_1^R\log(R/t)\,dt/t=\tfrac12\log^2 R=\ell^2/8$, we obtain
\[
 \E F\le\frac1{2d}+o(1),\qquad
 \Var F\le\frac1{8d^2}+o(1),\qquad
 T_{>R}\le A(R,L)+o(1)\le\frac1{2d}+o(1).
\]
Every row at $p>L$ has at most one nonzero entry, so its contribution
to $M$ vanishes. The remaining $d(1+\pi(L))$ possible rows each
have maximum at most one, where $\pi(L)$ counts primes up to $L$.
Thus $M=o(1)$. Inserting these bounds in \eqref{eq:main} and using
$d\ge2$ gives
\begin{equation}\label{eq:fixed}
 \tau\le\frac{\tau+1}{4}
       +\sqrt{\frac{\tau(1-\tau)}{32}}+o(1).
\end{equation}
If $\tau\ge (L-1)/(2L)$, then $\tau-(\tau+1)/4\ge1/8-o(1)$,
whereas the square root is at most $1/(8\sqrt2)$. This proves the
required strict inequality for every fixed $d\ge2$.

\section{Growing degree}\label{sec:growing}
Suppose now that $d\to\infty$. The first bound in \eqref{eq:primes}
and Lemma~\ref{lem:moments} give $\E F\le1/2+o(1)$ and
$\Var F\le1/(8d)+o(1)=o(1)$. Consequently \eqref{eq:main} reduces to
\[
 \tau\le M+\tau/2+T_{>R}+o(1).
\]
We prove that $M=o(1)$ and $T_{>R}\le1/5+o(1)$. Counting rows as
in fixed degree would lose a factor of $d$. Instead we group rows
first by the position of a maximum and then, for large primes, by
the set of their nonzero entries.

\subsection{Grouping rows by their maxima}
Take any collection of rows. For each $h\in[L]$ put
\[
 B_h=\sum_{u:\,h_u=h}\beta_u,\qquad V_h=\sum_{u:\,h_u=h}w_u .
\]
The sum of the rows in this group is $B_he_h+V_h$. Applying $Q$
gives $B_hQe_h=-QV_h$, so contraction and Cauchy--Schwarz yield
\begin{equation}\label{eq:group}
 B_h\sqrt{q_h}\le\|V_h\|_2,\qquad
 \sum_h B_h\sqrt{q_h}\le
 \left(L\sum_h\|V_h\|_2^2\right)^{1/2}.
\end{equation}

For the full collection of rows, $LM=\sum_h B_hq_h$ and
$q_h\le\sqrt{q_h}$. It therefore suffices to prove
$\sum_h\|V_h\|_2^2=o(L)$. The infinite rows contribute
$O(\sqrt L/H)$ to the Euclidean norm of the array
$(V_h(j))_{h,j}$ by \eqref{eq:A} and the triangle inequality.

For the finite rows, let $c_{p,h}$ be the sum of $\alpha_{p,i}(h)$
over rows at $p$ with $h_u=h$. This splits each residue class weight
among indices of that class. Splitting a nonnegative quantity can
only decrease the sum of squares, so \eqref{eq:local} gives
\[
 \sum_h c_{p,h}^2\le\min\{d^2,d+v_p(\Delta)\}.
\]
For $j\ne h$ the finite part of $V_h(j)$ is at most
\[
 \frac1{dH}\sum_{p\mid j-h}c_{p,h}v_p(j-h)\log p
\]
by \eqref{eq:spacing}. The weights $v_p(j-h)\log p$ sum to
$\log|j-h|\le\ell$. Weighted Cauchy--Schwarz and
$\sum_{j\ne h}v_p(j-h)\le L/(p-1)$ bound the squared norm of
the finite part by
\[
 \frac{L\ell}{d^2H^2}\sum_{p\le L}\frac{\log p}{p-1}
       \sum_h c_{p,h}^2
 \ll \frac{L\ell}{d^2H^2}
 \left(d^2\log\ell+d\ell+\frac{\log|\Delta|}{\ell}\right).
\]
Here we used the bound $d^2$ for $p\le\ell$ and $d+v_p(\Delta)$
for $p>\ell$. By \eqref{eq:height} and $H\ge\ell$, the right side is
$O(L((\log\ell)/\ell+1/d))=o(L)$. This proves $M=o(1)$.

\subsection{Large primes}\label{sec:large}
Set $Z=L^{7/10}$. By \eqref{eq:A} and \eqref{eq:primes}, the tails
at $R<p\le Z$ contribute at most
$\log(Z/R)/H+o(1)\le1/5+o(1)$ to $T_{>R}$.
If $d\le L^{1/3}$, then $d^2\ell^4<Z$ for large $L$. The remaining
contribution is at most $A(Z,L)+o(1)=o(1)$ by the second estimate
in \eqref{eq:primes}. We can therefore assume $d>L^{1/3}$.

Retain only the rows at $Z<p\le L$ with at least two positive
entries. Group together rows with the same support $S$. Each $S$
is the intersection of $[L]$ with one residue class modulo $p$.
Distinct supports at a common prime are disjoint. At different
primes $p,p'$ they meet in at most one index, since two common
indices would differ by a nonzero multiple of $pp'>L$.

Put $U=L/Z=L^{3/10}$, so $|S|\le2L/p\le2U$. As $p^2>L$, at
most one valuation in a row can exceed one. The valuations capped
at one are constant on $S$. Thus for $u=u_{p,i}$ of support $S$,
\[
 J_u=S\setminus\{h_u\},\qquad
 w_u=x_u\ind_{J_u},\qquad x_u=\frac{\log p}{dH}\alpha_{p,i}(h_u),
\]
where $\ind_J$ denotes the indicator vector of $J$. Let $x_{S,h}$
be the sum of $x_u$ over rows with support $S$ and $h_u=h$,
and set $x_S=\sum_h x_{S,h}$. By \eqref{eq:local},
\begin{equation}\label{eq:D}
 D=\sum_S |S|x_S^2
 \le\sum_{Z<p\le L}\frac{2L}{p}
       \frac{\log^2 p}{d^2H^2}\bigl(d+v_p(\Delta)\bigr)
 \ll L/d+U.
\end{equation}
For the first term use $\sum_{p\le L}(\log^2 p)/p\ll\ell^2$.
For the second use $L/p\le U$, $\log p\le\ell$ and
\eqref{eq:height}. In particular $UD=o(L)$, since
$U/d\le L^{-1/30}$ and $U^2=L^{3/5}$.

To estimate the weighted tails, sum
$\langle\ind_{J_u},Qu\rangle=0$ over the retained rows. This gives
\begin{equation}\label{eq:recover}
 0=\sum_u x_u\langle\ind_{J_u},Q\ind_{J_u}\rangle
   +\sum_u\beta_u\langle\ind_{J_u},Qe_{h_u}\rangle .
\end{equation}
The diagonal part of the first sum is exactly
$\sum_u\langle q,w_u\rangle$. Each ordered pair of distinct indices
belongs to at most one support $S$. Thus the coefficient of each
off-diagonal entry from $S$ is at most $x_S$. Since
$\sum_{j,t}Q_{jt}^2=k$, Cauchy--Schwarz bounds the off-diagonal
part in absolute value by
\[
 \left(k\sum_S|S|^2x_S^2\right)^{1/2}\le\sqrt{2kUD}=o(L).
\]

For the second sum, form $B_h,V_h$ using the retained rows alone.
Distinct supports containing $h$ are disjoint outside $h$. Hence
\[
 \sum_h\|V_h\|_2^2
 =\sum_S(|S|-1)\sum_{h\in S}x_{S,h}^2\le D .
\]
By \eqref{eq:group} and $\|\ind_{J_u}\|_2\le\sqrt{2U}$, the second
sum in \eqref{eq:recover} has absolute value at most
$\sqrt{2U}\sum_h B_h\sqrt{q_h}\le\sqrt{2ULD}=o(L)$.
The diagonal part is therefore $o(L)$ as well. After division by $L$
we obtain $T_{>R}\le1/5+o(1)$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:rank}]
In growing degree we have $\tau\le\tau/2+1/5+o(1)$, so
$\tau\le2/5+o(1)$. In fixed degree \eqref{eq:fixed} also excludes
$\tau\ge(L-1)/(2L)$ for large $L$. Any sequence of counterexamples
would have a subsequence of one of these two kinds. Thus
$\rank W=L(1-\tau)>(L+1)/2$ uniformly for large $L$.
\end{proof}

\begin{remark}
The proof also works with $L>1.83n$ in Theorem~\ref{thm:main}.
Indeed, \eqref{eq:fixed} and $\tau(1-\tau)\le1/4$ give
$\tau\le(1+1/\sqrt8)/3+o(1)$ in fixed degree, and growing degree
gives the smaller bound $2/5+o(1)$. Both limiting bounds are below
$83/183$. For an algebraic irrational shift, however,
$\rank W\le n+1$ would give $\tau\ge1-(n+1)/L>83/183-1/L$.
The transcendental case already gives $L\le n+1$.
\end{remark}

\paragraph{Acknowledgments.}
OpenAI Codex contributed substantially to the ideas, proofs and
literature review, wrote most of the manuscript and produced the
verification code. Lean~4 checks cover the transcendental case,
the deduction of Theorem~\ref{thm:main} from Proposition~\ref{prop:rank}
and selected inequalities. The matrix construction and the analytic
estimates remain outside the formalization.

\pdfbookmark[1]{References}{paper.references}


\begin{thebibliography}{9}
\small\raggedright
\setlength{\itemsep}{3pt}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}
\bibitem{Cassels}
J.~W.~S. Cassels, \href{https://doi.org/10.1112/jlms/s1-36.1.177}{Footnote to a note of Davenport and Heilbronn},
\emph{J. London Math. Soc.} \textbf{36} (1961), 177--184.

\bibitem{GM}
L. Greni\'e and G. Molteni,
\href{https://arxiv.org/abs/1312.4463v4}{Explicit versions of the prime
ideal theorem for Dedekind zeta functions under GRH},
\href{https://doi.org/10.1090/mcom3031}{\emph{Math. Comp.} \textbf{85} (2016), 889--906}.

\bibitem{H}
L. Hajdu,
\href{https://math.unideb.hu/sites/default/files/inline-files/segysegaprev.pdf}{Arithmetic progressions in linear combinations of $S$-units},
\emph{Period. Math. Hungar.} \textbf{54} (2007), 175--181.

\bibitem{HL}
L. Hajdu and F. Luca,
\href{https://doi.org/10.1007/s00013-010-0111-7}{On the length of arithmetic progressions in linear combinations of $S$-units},
\emph{Arch. Math.} \textbf{94} (2010), 357--363, with
\href{https://math.unideb.hu/sites/default/files/inline-files/corrigendum_rev.pdf}{corrigendum},
\textbf{103} (2014), 399--400.

\bibitem{Jo}
S. Jo, \href{https://hexagonmath.org/pdf/2612.04484v1}{The longest
arithmetic progression in a complex product set},
Hexagon Math 2612.04484v1 (2026).

\bibitem{Mine}
M. Mine, \href{https://arxiv.org/pdf/2410.09558v2#page=3}{An upper bound for the
number of smooth values of a polynomial and its applications},
arXiv:2410.09558v2 (2025).

\bibitem{ERH}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/README.md}{The extended Riemann hypothesis for Dedekind zeta functions},
OpenAI Math Release, 11 December 2026 edition.

\bibitem{RV}
A. Riazanov and M. Vyalyi,
\href{https://arxiv.org/abs/1704.06507v1}{Exploring the bounds on the
positive semidefinite rank}, arXiv:1704.06507v1 (2017).

\bibitem{W}
R.~T. Worley,
\href{https://doi.org/10.1017/S1446788700006376}{On a result of Cassels},
\emph{J. Austral. Math. Soc.} \textbf{11} (1970), 191--194.
\end{thebibliography}
\end{document}